\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,mathtools,amssymb}
\usepackage[expansion=false]{microtype}
\usepackage[width=155mm,height=236mm,headheight=14pt,headsep=15pt]{geometry}
\usepackage{xcolor}
\definecolor{ink}{RGB}{25,64,100}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink,
pdftitle={Variation of Fourier partial sums for the quarter Cantor measure},
pdfsubject={Harmonic analysis on spectral measures}]{hyperref}
\usepackage{bookmark}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}

\numberwithin{equation}{section}

\newcommand{\E}{\mathbb E}
\newcommand{\Prb}{\mathbb P}
\newcommand{\dd}{\,d}
\newcommand{\eps}{\varepsilon}
\newcommand{\1}{\mathbf 1}
\newcommand{\cD}{\mathcal D}
\newcommand{\cP}{\mathcal P}
\newcommand{\cT}{\mathcal T}
\newcommand{\cM}{\mathcal M}
\newcommand{\cV}{\mathcal V}
\newcommand{\cL}{\mathcal L}
\newcommand{\cB}{\mathcal B}
\newcommand{\cA}{\mathcal A}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\av}[2]{\langle #1\rangle_{#2}}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}

\DeclareMathOperator{\size}{size}
\DeclareMathOperator{\dens}{dens}

\allowdisplaybreaks[2]
\title[Variation of Cantor Fourier sums]{Variation of Fourier partial sums for the quarter Cantor measure}
\date{}
\begin{document}
\begin{abstract}
We study Fourier series for the quarter Cantor measure in the increasing
order of the canonical spectrum. For \(1<p<\infty\) and \(1\le r<\infty\),
the \(r\)-variation of the full sequence of partial sums is bounded on
\(L^p\) precisely when \(r>\max\{2,p'\}\). In particular, the partial sums
converge almost everywhere for every \(L^p\) function in this range of
\(p\). At \(p=r'\), \(r>2\), we obtain a restricted weak estimate and show
quantitatively why strong type fails on indicators of cylinders.
We decompose frequency intervals into dyadic blocks. The corresponding
wave packets extend beyond their spatial cylinders. We prove that the
two-thirds powers of their displacement bounds are summable and use
this estimate to control both the packing of trees and the contribution
of packets near their boundaries.
\end{abstract}
\maketitle

\section{Introduction}

Let \(\mu\) be the distribution of
\[
  x=\sum_{i\ge1}2\omega_i4^{-i},\qquad
  \Prb(\omega_i=0)=\Prb(\omega_i=1)=\tfrac12,
\]
with independent digits, and write \(K=\operatorname{supp}\mu\).
For \(n=\sum_{i\ge0}n_i2^i\), \(n_i\in\{0,1\}\), define
\[
 \lambda_n=\sum_{i\ge0}n_i4^i,\qquad
 e_\xi(x)=\exp(2\pi i\xi x).
\]
The sequence \((\lambda_n)_{n\ge0}\) lists the canonical spectrum in
increasing order. The corresponding exponentials form the orthonormal
basis of Jorgensen and Pedersen \cite{JP}. Set
\[
 T_N f=\sum_{0\le n<N}\ip f{e_{\lambda_n}}e_{\lambda_n},
 \qquad \ip fg=\int_K f\overline g\dd\mu,\qquad T_0 f=0.
\]
We use the seminorm
\[
 V^r(z_N:N\ge0)=\sup_{0\le N_0<\cdots<N_L}
 \biggl(\sum_{k=1}^L |z_{N_k}-z_{N_{k-1}}|^r\biggr)^{\frac1r}
\]
over all finite strings. Write \(\cV_r f=V^r(T_Nf:N\ge0)\).
The inclusion of \(N=0\) gives pointwise control of the maximal operator.

\begin{theorem}\label{thm:main}
Let \(1<p<\infty\) and \(1\le r<\infty\). Then
\begin{equation}\label{eq:main}
 \norm{\cV_r f}_p\le C_{p,r}\norm f_p
 \qquad\text{if and only if}\qquad
 r>\max\{2,p'\},\qquad p'=\frac{p}{p-1}.
\end{equation}
For \(r>2\) and \(s=r'\) one has the restricted weak estimate
\begin{equation}\label{eq:restricted}
 \sup_{u>0}u\,\mu\{\cV_r f>u\}^{1/s}\le C_r\mu(F)^{1/s}
 \qquad (|f|\le\1_F).
\end{equation}
Strong type at \(p=s\) fails even on indicators.
\end{theorem}

\begin{corollary}\label{cor:carleson}
For every \(1<p<\infty\),
\[
 \bigl\|\sup_{N\ge1}|T_N f|\bigr\|_p\le C_p\norm f_p.
\]
For \(f\in L^p(\mu)\), \(T_N f\) converges to \(f\) in \(L^p\) and
\(\mu\)-almost everywhere as \(N\to\infty\) through all integers.
\end{corollary}

\subsection{The distinction between two orders of truncation}
The level sums \(T_{2^j}\) retain all words of length \(j\). Their
kernels factor over the spatial digits. Strichartz \cite{Str} developed
the convergence theory of such sums. Tang and Wu \cite{TW} obtained
the weak \((1,1)\) maximal estimate for level sums of the canonical
quarter Cantor system. Ai, Jiang and Lei \cite{AJL} treated signed and scaled spectra
and smooth summation. The signed level comparison, level variation
and its endpoint obstruction appear in \cite[Theorems 1.1, 1.3 and
1.4]{CM}. Estimates on fixed disjoint frequency intervals and norm
convergence in the increasing order are given in
\cite[Theorem 1.1 and Corollary 4.3]{CLP}. As explained in
\cite[Section 6]{CLP}, those estimates place the supremum over cuts
outside the spatial norm. In the present problem each point may
select a different collection of intervals. We include the required
level estimates and both sharpness arguments so that the passage
to arbitrary cuts can be checked independently.

The range in \eqref{eq:main} is the range of the variation norm
Carleson theorem of Oberlin, Seeger, Tao, Thiele and Wright
\cite{OSTTW}. We use the organization by bitiles, trees, size and
density from time-frequency analysis, in particular the Walsh
variation argument of Hyt\"onen, Lacey and Parissis \cite{HLP}.
The present packets are exponential polynomials. Multiplication by
the conjugate exponential at the top frequency changes their frequency digits
to signed digits. Their spatial tails persist under this modulation.

\subsection{Structure of the argument}
A packet has a center cylinder \(I\) of generation \(j\). On the
cylinder obtained from \(I\) by a prescribed change of digits \(\eta\)
its normalized amplitude is bounded by \(w_\eta\). The estimate
\[
 \sum_\eta (1+h_\eta)^m w_\eta^{2/3}<\infty
 \qquad(m\ge0)
\]
will be used twice. Here \(h_\eta\) counts the digits from the earliest
change to the end of the word. A test at a displaced center with
threshold \(\sigma w_\eta^{-1/3}\) costs \(w_\eta^{2/3}\) in the
packing estimate. The same test leaves \(w_\eta^{2/3}\) to sum in
the tree estimate. At the initial scale of the selection we use
a sum of displaced spatial averages. This distinction
preserves the restricted endpoint in \eqref{eq:restricted}.

Section~\ref{sec:packets} establishes the packet bounds.
Section~\ref{sec:levels} treats signed level sums and local square
functions. Sections~\ref{sec:model}--\ref{sec:selection} give the model
and the two selection arguments. Section~\ref{sec:tree} proves the
tree estimate. Section~\ref{sec:sum} assembles the estimates, and
Section~\ref{sec:sharp} proves necessity.

\section{Packets and spatial displacements}\label{sec:packets}

Write \(\cD_j\) for the cylinders of generation \(j\), with
\(\cD_0=\{K\}\). For \(I\in\cD_j\) let \(x_I\) be the point with
the given prefix and a zero tail. Put \(|I|=\mu(I)=2^{-j}\),
\(I_j(x)\) for the cylinder through \(x\), and
\(\av fI=|I|^{-1}\int_I f\dd\mu\). The diameter of \(I\) is
\(\frac23 4^{-j}\). We also use \(|F|=\mu(F)\) for measurable
spatial sets. Frequency intervals always refer to integer indices,
are half open, and have counting measure as length.

For a nonnegative integer \(\eta\) let \(h_\eta\) be its binary length,
with \(h_0=0\). For \(j\ge h_\eta\) let \(\tau_\eta I\) change the last
\(h_\eta\) digits of \(I\) by addition modulo two in each digit.
The units digit acts on the last spatial digit. Thus \(\tau_\eta\)
is an involution on \(\cD_j\), and taking \(l\) generations of ancestors
changes the displacement to \(\lfloor\eta/2^l\rfloor\). Sums over
displacements at generation \(j\) use \(h_\eta\le j\).

For signs \(\sigma_i\in\{-1,1\}\) put
\[
 D_j^\sigma(x,y)=\prod_{i=1}^{j}\bigl(1+e_{\sigma_i4^{i-1}}(x-y)\bigr).
\]
We omit \(\sigma\) when the signs are positive. Take \(D_0=1\).
The modulus is independent of the signs.

\begin{lemma}[Displacement bound]\label{lem:w}
There are positive numbers \(w_\eta\le1\), \(w_0=1\), and
\(0<\rho<1\) such that
\begin{equation}\label{eq:pressure}
 \sum_{h_\eta=h}w_\eta^{2/3}\le C\rho^h\qquad(h\ge0).
\end{equation}
For \(x\in I\in\cD_j\), \(y\in\tau_\eta I\), one has
\begin{align}
 2^{-j}|D_j^\sigma(x,y)|&\le w_\eta,\label{eq:amp}\\
 2^{-j}|D_j^\sigma(x,y)-D_j^\sigma(x',y)|
   &\le C(1+h_\eta)w_\eta 4^{j-k}
       \quad(x'\in I_k(x),\ k\ge j).\label{eq:osc}
\end{align}
These estimates hold with the variables interchanged.
\end{lemma}

\begin{proof}
Put \(a=\pi/6\). Process the first \(j\) digit pairs from right to
left. Begin with \(u=1\), and use the following factors and updates.
\[
 \begin{array}{c|c|c}
 &\text{factor}&\text{new value of }u\\ \hline
 \text{equal digits}&1&u/4\\
 \text{different digits}&\sin(au)&(3+u)/4
 \end{array}
\]
Let \(w_\eta\) be the product of these factors. Extra equal digits
on the left do not affect it. To verify the rule, before processing
digit \(i\) the quantity
\[
 \biggl|3\sum_{l>i}(\omega_l(x)-\omega_l(y))4^{i-l}\biggr|
\]
is bounded by \(u\). Its new bound is given by the table. The modulus
of the \(i\)-th normalized factor of the kernel is the absolute cosine
of \(\pi4^{i-1}(x-y)\). At a mismatch this is the absolute sine of
the tail phase, whose modulus is at most \(au\). This gives
\eqref{eq:amp}.

If the next mismatch to the right of \(i\) is at \(i+d\), or
\(i+d=j+1\) when there is none, the value before processing \(i\)
is at least \(\frac34 4^{1-d}\). Consequently a mismatch factor is
at least \(c4^{1-d}\). In the telescoping difference of the normalized
products the changed factor costs at most \(C4^{i-1-k}\).
Removing the corresponding bound in the product costs at most
\(C4^{d-1}\) at a mismatch. Each such term is at most
\(C4^{j-k}w_\eta\), and there are at most \(h_\eta\) of them.
The equal-digit terms sum geometrically, proving \eqref{eq:osc}.

It remains to check the exponent \(2/3\). On nonnegative functions
of \(0\le u\le1\) define
\[
 Lg(u)=g(u/4)+\sin(au)^{2/3}g((3+u)/4),\qquad
 v(u)=u^{2/3}(1+u/8).
\]
We record details of the strict contraction \(Lv\le\rho v\), since
replacing the sine by its linear upper bound throughout loses a useful
margin. Put
\[
 t(u)=\frac{3+u}{4}\frac{11}{21}\biggl(1-\frac{u^2}{23}\biggr).
\]
For \(u>0\), \(\frac{3+u}{4}\frac{\sin(au)}{u}\le t(u)\).
Indeed \(a<11/21\), and for \(b=11/21\) the Taylor upper bound
\(\sin(bu)\le bu(1-b^2u^2/6+b^4u^4/120)\) suffices since
\(b^2/6-b^4/120>1/23\). The tangent inequality
\(t^{2/3}\le 8t/9+3/16\) and \(4^{-2/3}<397/1000\) give
\[
 \frac{v(u)-Lv(u)}{u^{2/3}}\ge P(u)
 =1+\frac u8-\frac{397}{1000}\biggl(1+\frac u{32}\biggr)
  -\biggl(\frac89t(u)+\frac3{16}\biggr)\biggl(1+\frac{3+u}{32}\biggr).
\]
The coefficients of \(u^2,u^3,u^4\) are respectively
\(451/34776,209/34776,11/69552\). Direct substitution gives
\(P(3/4)>1/500\) and \(|P'(3/4)|<1/500\).
Convexity and the tangent at \(3/4\) give \(P(u)>1/2000\) on
\([0,1]\). This proves the claimed contraction, including \(u=0\)
by continuity.

For \(h\ge1\) the final digit processed in a displacement of length
\(h\) must be a mismatch. Thus the sum in \eqref{eq:pressure} equals
\(L^{h-1}[\sin(a\,\cdot)^{2/3}](1)\). The function in brackets is
bounded by \(v\), proving \eqref{eq:pressure}.
\end{proof}

For a dyadic frequency interval \(\omega=[t,t+2^j)\) with \(2^j\mid t\)
and a spatial cylinder \(I\in\cD_j\), define
\begin{equation}\label{eq:packet}
 \phi_{I,\omega}(x)=|I|^{1/2} e_{\lambda_t}(x)D_j(x,x_I),
 \qquad
 c(I,\omega)=|I|^{-1/2}\ip f{\phi_{I,\omega}} .
\end{equation}
Let \(P_\omega\) denote orthogonal projection onto the frequencies
indexed by \(\omega\). Its kernel is \(e_{\lambda_t}(x-y)D_j(x,y)\),
since \(\lambda_{t+n}=\lambda_t+\lambda_n\) for \(0\le n<2^j\).

\begin{lemma}[Packet identities]\label{lem:packets}
For fixed \(\omega\), the packets in \eqref{eq:packet} are an
orthonormal basis of the range of \(P_\omega\). In particular
\begin{equation}\label{eq:expand}
 P_\omega f(x)=e_{\lambda_t}(x)\sum_{I\in\cD_j}
                 c(I,\omega)2^{-j}D_j(x,x_I).
\end{equation}
For \(\omega\subsetneq\omega'\) of lengths \(2^j,2^k\), respectively,
and \(I\in\cD_j,\ J\in\cD_k\), write \(J^{(k-j)}=\tau_\eta I\),
where the superscript denotes the indicated ancestor. Then
\begin{equation}\label{eq:gram}
 |\ip{\phi_{I,\omega}}{\phi_{J,\omega'}}|
 \le\sqrt{\frac{|J|}{|I|}}\,w_\eta .
\end{equation}
Disjoint frequency intervals give zero inner product.
\end{lemma}
\begin{proof}
Orthogonality of exponentials follows by averaging the spatial digit
one place after the lowest differing binary digit of their indices.
For \(I\ne I'\) the last mismatch of their prefixes makes
\(D_j(x_I,x_{I'})=0\). At equal points the value is \(2^j\).
The \(2^j\) packets are therefore orthonormal in a space of dimension
\(2^j\). For the nested case, restricting the frequency expansion of
the larger packet to the smaller interval gives an inner product of
modulus \(\sqrt{|I||J|}\,|D_j(x_I,x_J)|\) by the same no-carry
addition rule. Apply \eqref{eq:amp}.
\end{proof}

We will also use a bound for inputs outside a fixed cylinder.
If \(U\in\cD_d,\ j\ge d,\ x\in U\), then
\begin{equation}\label{eq:exterior}
 \biggl(\sum_{|\omega|=2^j}|P_\omega(f\1_{K\setminus U})(x)|^2
       \biggr)^{\frac12}\le C\rho^{j-d}\norm f_\infty .
\end{equation}
Here and below intervals of a specified length in such sums are dyadic.
In fact the characters \(e_{\lambda_t}\), \(2^j\mid t\), are orthonormal
for normalized measure on any \(J\in\cD_j\). The first differing bit
of two such indices has position at least \(j\), so the spatial digit
that gives cancellation is still free on \(J\). Apply Bessel's
inequality on each \(J\subset K\setminus U\) to \(D_j(x,\cdot)f\),
and then the triangle inequality in \(\ell^2\). The result is bounded by
\[
 \norm f_\infty\sum_{J\subset K\setminus U,\ J\in\cD_j}
 |J|\sup_{y\in J}|D_j(x,y)|
 \le \norm f_\infty\sum_{h_\eta>j-d}w_\eta .
\]
This proves \eqref{eq:exterior} by \eqref{eq:pressure}.

\section{Signed levels and localized square functions}\label{sec:levels}

Let \(E_j\) be conditional expectation on \(\cD_j\), and \(S_j^\sigma\)
the operator with kernel \(D_j^\sigma\). Its frequency set consists of
the sums \(\sum_{i=1}^j\eps_i\sigma_i4^{i-1}\), \(\eps_i\in\{0,1\}\).
The same digit cancellation shows orthonormality. In particular,
\(S_j^\sigma 1=1\) and \(S_0^\sigma=E_0\).
For a measurable function \(g\) write
\(\norm g_{p,\infty}=\sup_{u>0}u\mu\{|g|>u\}^{1/p}\).

\begin{lemma}[Signed level estimate]\label{lem:levels}
Uniformly in \(\sigma\),
\begin{align}
 \sum_{j\ge0}\norm{(S_j^\sigma-E_j)g}_2^2
   &\le C\norm g_2^2,\label{eq:compare}\\
 \norm{V^r(S_j^\sigma g:j\ge0)}_{2,\infty}
   &\le C_r\norm g_2\qquad (r>2).\label{eq:signedvar}
\end{align}
\end{lemma}
\begin{proof}
From \eqref{eq:amp}--\eqref{eq:osc} and \eqref{eq:pressure},
the absolute row and column integrals of \(D_j^\sigma\) are bounded.
Restricting to pairs in different generation \(k\) cylinders costs
at most \(C\rho^{j-k}\) for \(k\le j\). Also
\[
 \int_K|D_j^\sigma(x,y)-D_j^\sigma(x,y')|\dd\mu(x)
 \le C4^{j-k}\qquad(y'\in I_k(y),\ k\ge j).
\]
Put \(R_j=S_j^\sigma-E_j\) and \(d_k=E_k-E_{k-1}\) for \(k\ge1\).
For \(u=d_k g\) and \(j\ge k\),
\[
 R_ju(x)=\int_{K\setminus I_k(x)}
 D_j^\sigma(x,y)(u(y)-u(x))\dd\mu(y).
\]
The Schur test and the row bound give
\(\norm{R_ju}_2\le C\rho^{j-k}\norm u_2\).
For \(j<k\), \(R_ju=S_j^\sigma(1-E_{k-1})u\).
The kernel of the latter operator subtracts from \(D_j^\sigma(x,y)\)
its average in the second variable on \(I_{k-1}(y)\). Its absolute
column integrals are at most \(C4^{j-k+1}\) and its absolute row
integrals are bounded. Another Schur test gives
\(\norm{R_ju}_2\le C2^{j-k}\norm u_2\).
Since \(R_jE_0=0\), convolution with a summable geometric sequence on
the scale indices and orthogonality of \(d_k g\) prove \eqref{eq:compare}.

For clarity we give the weak \(L^2\) martingale argument. For a finite
martingale \(M_j=E_jg\), start at time zero and stop successively when
the distance from the last stopped value first exceeds \(a>0\).
Write \(J_a\) for the number of completed jumps. Orthogonality of
stopped martingale increments gives \(a^2\E J_a\le\norm g_2^2\),
by also appending the final time. Every interval \((u,v]\) with
\(|M_v-M_u|>2a\) includes a stop. On \(\{\sup_j|M_j|\le t\}\),
binning the increments of any partition by size gives
\[
 V^r(M)^r\le C_r\sum_{2^l\le 2t}2^{lr}J_{2^{l-1}} .
\]
One may use the bins \((2^l,2^{l+1}]\). Markov's inequality and
\(r>2\) bound the probability that the right side exceeds \(t^r\)
by \(C_rt^{-2}\norm g_2^2\). Doob's inequality controls the discarded
event. Finally \(V^r(z_j)\le2(\sum_j|z_j|^2)^{1/2}\) for \(r\ge2\).
Apply this to \(R_jg\) and pass to the limit to obtain \eqref{eq:signedvar}.
\end{proof}

\subsection{Maximal functions for displaced cylinders}
For \(g\ge0\), define
\[
 M_\eta g(x)=\sup_{j\ge h_\eta}\av g{\tau_\eta I_j(x)}.
\]
It has weak \((1,1)\) constant at most \(1+h_\eta\).
Indeed cover the cylinders on which the average exceeds the threshold
by the maximal such cylinders \(U\). For a testing cylinder of
generation \(j\) whose image lies in \(U\in\cD_d\), its original
position lies in \(U\) if \(j-d\ge h_\eta\). At each of the other
at most \(h_\eta\) generations it lies in one displacement of \(U\).
The assertion follows upon summing their measures.
Thus \(M_\eta\) has norm at most \(C_t(1+h_\eta)\) on \(L^t\) for
\(1<t<\infty\). 
For displacements \(\eta,\zeta\) write \(\gamma=\eta\oplus\zeta\)
for digitwise addition modulo two, and \(H=h_\eta+h_\zeta\).
For \(g\ge0\) use the positive maximal operator
\begin{equation}\label{eq:majorant}
 \cM g=\sum_{\eta,\zeta\ge0}(1+H)^2 w_\eta w_\zeta
       \sum_{l=0}^{H} M_{\lfloor\gamma/2^l\rfloor}g .
\end{equation}
This is a sum of displaced averages. It is of weak type \((1,1)\)
and bounded on \(L^\infty\). To check the first assertion, index its
individual terms by \(i=(\eta,\zeta,l)\) and call them \(Y_i\).
Their weak constants are bounded by \(b_i=(1+H)^3w_\eta w_\zeta\).
Take \(d_i=c2^{-3H}\) with \(c>0\) so small that \(\sum_i d_i\le1/2\),
using that at most \((H+1)^2 2^H\) indices have a given \(H\).
At height \(u>0\) discard the union of the sets \(\{Y_i>u\}\).
The terms with \(Y_i\le d_i u\) sum to at most \(u/2\).
Integration of the distribution functions gives
\[
 \int_{\{d_i u<Y_i\le u\}}Y_i\dd\mu
 \le b_i(1+\log(1/d_i))\norm g_1 .
\]
The right sides sum to \(O(\norm g_1)\) by \eqref{eq:pressure}.
Markov's inequality proves the claim. The \(L^\infty\) bound follows
directly from the same summability.

For \(x\in I\in\cD_j\), \eqref{eq:packet} gives
\begin{equation}\label{eq:coefM}
 |c(I,\omega)|\le\sum_\eta w_\eta \av{|f|}{\tau_\eta I}
              \le \cM|f|(x).
\end{equation}
A second application of the first inequality, at the displaced centers,
gives the useful single-scale estimate
\begin{equation}\label{eq:double}
 \sum_\eta(1+h_\eta)w_\eta |c(\tau_\eta I,\omega)|
 \le\sum_{\eta,\zeta}(1+h_\eta)w_\eta w_\zeta
       \av{|f|}{\tau_{\eta\oplus\zeta} I}\le\cM|f|(x).
\end{equation}

\subsection{A square function along a frequency path}
Fix an integer \(\xi\ge0\). At scale \(j\), take the dyadic interval of
length \(2^{j+1}\) through \(\xi\), and write \(\omega_j(\xi)\) for
its child missing \(\xi\). The \(\omega_j(\xi)\) are disjoint.
For \(U\in\cD_d\), define
\[
 B_{\xi,U}f(x)=
 \biggl(\sum_{j\ge d}|c(I_j(x),\omega_j(\xi))|^2\biggr)^{\frac12},
 \qquad x\in U .
\]
\begin{lemma}\label{lem:local}
For every \(x_0\in U\),
\begin{equation}\label{eq:local}
 \norm{\1_U B_{\xi,U} f}_{1,\infty}
 \le C|U|\,\cM |f|(x_0).
\end{equation}
All estimates persist after deletion of any terms in the square sum.
\end{lemma}
\begin{proof}
Write \(\xi_i\) for the binary digits of \(\xi\), and put
\(\sigma_i=1-2\xi_{i-1}\) for \(i\ge1\).
Subtracting \(\lambda_\xi\) from the frequencies indexed by
\(\omega_j(\xi)\) yields the signed differences
\[
 \sigma_{j+1}4^j+\sum_{i=1}^j\eps_i\sigma_i4^{i-1}
 \quad(\eps_i\in\{0,1\}).
\]
Consequently the demodulated packet \(e_{-\lambda_\xi}\phi_{I,\omega_j(\xi)}\)
is, up to a constant of modulus one,
\(|I|^{1/2}e_{\sigma_{j+1}4^j}D_j^\sigma(\cdot,x_I)\).
This follows also by factoring out the negative digit shifts in the
product for \(D_j^\sigma\).

For \(U=K\) the linear map into \(\ell^2\) before taking the pointwise
norm is an \(L^2\) contraction by Lemma~\ref{lem:packets}. Apply it to
the demodulated input \(e_{-\lambda_\xi}f\) with the demodulated packets.
For \(y,y'\in J\in\cD_k\) its vector kernel \(A(x,y)\) satisfies
\[
 \int_{K\setminus J}\norm{A(x,y)-A(x,y')}_{\ell^2}\dd\mu(x)
 \lesssim\sum_{j<k}4^{j-k}+\sum_{j\ge k}\rho^{j-k}\lesssim1 .
\]
Indeed the \(j\)-th kernel entry on \(I\in\cD_j\) has modulus
\(|D_j(y,x_I)|\). For \(j<k\) use \eqref{eq:osc} and
\(|e_{\sigma_{j+1}4^j}(y)-e_{\sigma_{j+1}4^j}(y')|\lesssim4^{j-k}\),
then sum in \(I\) with weights \(|I|\). For \(j\ge k\) only
displacements of length greater than \(j-k\) occur outside \(J\).

For completeness, at height \(u\ge\norm f_1\) replace the demodulated
input on the maximal cylinders with average modulus greater than \(u\)
by its average. The replaced function has squared \(L^2\) norm at most
\(2u\norm f_1\), by the parent bound and differentiation. The discarded
parts have mean zero, total \(L^1\) norm at most \(2\norm f_1\) and
support of measure at most \(\norm f_1/u\). Subtracting the kernel at
one point of each bad cylinder and using the last display bounds the
output of these parts off their union in \(L^1(\ell^2)\) by \(C\norm f_1\).
Chebyshev's inequality gives the global weak estimate. The case
\(u<\norm f_1\) is automatic.

Apply this estimate to \(f\1_U\). For \(f\1_{K\setminus U}\) use the
sum of the absolute values in place of the square function. At
\(j=d+l\) a term of \eqref{eq:coefM} can contribute only if
\(h_\eta>l\). Summing over \(I\subset U\) of generation \(j\) gives
at most \(|U|w_\eta\av{|f|}{\tau_{\lfloor\eta/2^l\rfloor}U}\)
for that displacement. Sum in \(l,\eta\) and use \eqref{eq:majorant}.
\end{proof}

\section{The finite model}\label{sec:model}

Fix \(r>2\), \(s=r'=\frac{r}{r-1}<2\), and a truncation depth \(D\).
We use all integer cuts between \(0\) and \(2^D\).
A bitile \(P\) is a pair \((I_P,\Omega_P)\), where \(I_P\in\cD_j\)
and \(\Omega_P\subset[0,2^{D+1})\) is dyadic of length \(2^{j+1}\),
\(0\le j\le D\). Order bitiles by
\[
 P\le Q \quad\Longleftrightarrow\quad
 I_P\subseteq I_Q,\quad \Omega_Q\subseteq\Omega_P .
\]
In each of two models we designate the same side of every
\(\Omega_P\) as the input child \(\omega_P\), and denote its sibling
by \(\omega_P^*\). Write \(\phi_P=\phi_{I_P,\omega_P}\) and
\(c_P=c(I_P,\omega_P)\). A top \(Q\) determines a tree of all
bitiles \(P\le Q\) in the current collection. A top frequency is
an integer \(\xi\in\Omega_Q\). Its lacunary part consists of the
\(P\) with \(\xi\in\omega_P^*\), and the rest have
\(\xi\in\omega_P\). At each depth there is just one possible
frequency interval in the tree. At distinct lacunary depths the
input children are disjoint.

\subsection{Linearization}
Choose a measurable increasing string \(0\le N_0<\cdots<N_L\le2^D\)
at each \(x\), and scalars \(\alpha_k(x)\) with
\(\sum_k|\alpha_k(x)|^s\le1\). Strings may have variable length.
For a measurable set \(G\) we estimate the integral over \(G\) of
\(\sum_k\alpha_k(T_{N_k}-T_{N_{k-1}})f\).
Because there are finitely many strings, choosing a maximizing string
and the norming \(\ell^s\) coefficients recovers the integral of the
truncated variation. These choices can be made measurably by breaking
ties in a fixed order.

Partition each \([a,b)=[N_{k-1},N_k)\) into maximal dyadic intervals.
Each is a child of a dyadic parent. If the parent is
\(\Omega_P=[u,v)\) with midpoint \(m\), the precise selection rules are
\begin{equation}\label{eq:rules}
 \begin{array}{c|c|c}
 \text{input}&\text{condition }A_{P,k}&\text{testing index }\nu_k\\ \hline
 [u,m)&a\le u,\quad m\le b<v&N_k\\
 {[m,v)}&u<a\le m,\quad v\le b&N_{k-1}-1 .
 \end{array}
\end{equation}
The value \(-1\) never belongs to a frequency interval.
In each case the child is covered and its parent is not. The enlarged
root accounts also for the interval \([0,2^D)\).
Within each model, at most one \(k\) is selected per parent at a point,
since the increment intervals are disjoint and each selected interval
contains the given input child. The testing index then lies in \(\omega_P^*\).

For each model sum over the time cylinders at the corresponding
depth. We obtain the form
\begin{equation}\label{eq:form}
 \cL(\cP)=\int_G\sum_{P\in\cP}\1_{I_P}(x)P_{\omega_P}f(x)
                       \sum_k\alpha_k(x)\1_{A_{P,k}}(x)\dd\mu(x).
\end{equation}
The sum of the two full forms equals the desired integral. Notice that
the entire projected function is evaluated on \(I_P\). Formula
\eqref{eq:expand} will be used to distinguish the packet centered
there from the packets centered elsewhere.

\subsection{Collections and numerical bounds}
We sometimes work inside a cylinder \(U_0\) and use only bitiles with
\(I_P\subseteq U_0\). An upper set in this universe means that whenever
it contains \(P\) it also contains each \(Q\ge P\) in the universe.
Removing the full tree below a top leaves an upper set. In particular,
if \(P\le Q\) are in such a tree, all intermediate bitiles belong to it.
For a nonempty upper set \(\cP\) put
\begin{align}
 \size(\cP)^2
 &=\sup_{Q\in\cP,\,\xi\in\Omega_Q}
 \frac1{|I_Q|}\sum_{\substack{P\in\cP,\ P\le Q\\ \xi\in\omega_P^*}}
                        |I_P|\,|c_P|^2,\label{eq:size}\\
 \dens(\cP)^s
 &=\sup_{Q\in\cP}\frac1{|I_Q|}
      \int_{I_Q\cap G}\sum_{\nu_k(x)\in\Omega_Q}
                         |\alpha_k(x)|^s\dd\mu(x),\label{eq:density}\\
 B(\cP)
 &=\sup_{P\in\cP,\ h_\eta\le j(P)}
       w_\eta^{1/3}|c(\tau_\eta I_P,\omega_P)|,\label{eq:point}
\end{align}
where \(j(P)\) is the generation of \(I_P\). Empty suprema are zero.
We always use the density of the upper set before removing a tree.
This convention allows its use at intermediate bitiles.
The size bounds each \(|c_P|\) by taking \(Q=P\) and a frequency
in \(\omega_P^*\).

\begin{lemma}[Initial size]\label{lem:initial}
Suppose every \(I_P\) in an upper set \(\cP\) has a point where
\(\cM|f|\le a\). Then \(\size(\cP)\lesssim a\).
\end{lemma}
\begin{proof}
Fix \(Q,\xi\) in \eqref{eq:size} and set \(U=I_Q\).
Write the summands in its square function as \(|c_P|^2\1_{I_P}\).
For every cylinder \(J\subseteq U\) the square root of the sum of
terms with \(I_P\subseteq J\) has weak \(L^1\) norm at most
\(Ca|J|\). Indeed if there is any term, its cylinder gives a good
point in \(J\), so Lemma~\ref{lem:local} applies. The selected
frequency child is precisely \(\omega_{j(P)}(\xi)\).
Each \(|c_P|\le a\) by \eqref{eq:coefM}. Starting at \(J\), stop
on the first cylinders where the accumulated square sum exceeds
\(L^2a^2\). Their total measure is at most \(|J|/2\) for a fixed
large \(L\). The stopped sum is at most \((L^2+1)a^2\).
Restart on strict descendants of the stopping cylinders, using the
same weak estimate with the earlier terms deleted. The total masses
of successive generations decrease geometrically. Integration proves
the claimed bound, with the case \(a=0\) immediate.
\end{proof}

\section{Selection and packing}\label{sec:selection}

We give the packing arguments for the packets in \eqref{eq:packet}.
For incomparable bitiles \(P,R\), the rectangles
\(I_P\times\Omega_P\) and \(I_R\times\Omega_R\) are disjoint. Indeed, if
both coordinates intersect, dyadic nesting and the relation
\(|I_P||\Omega_P|=2\) make the bitiles comparable. Throughout, removing a top means taking its full tree in the
remaining upper set.

\begin{lemma}[Density selection]\label{lem:dens}
For \(b>0\) one can remove trees of total top measure at most
\(|G\cap U_0|b^{-s}\) leaving density at most \(b\).
\end{lemma}
\begin{proof}
Take maximal bitiles violating the bound in \eqref{eq:density}.
They are incomparable. At each \((x,\nu_k(x))\) at most one rectangle
is counted. Sum the defining lower bounds and use
\(\sum_k|\alpha_k|^s\le1\). Remove the selected tops one at a time.
\end{proof}

\begin{lemma}[Displaced point selection]\label{lem:point}
For \(a>0\) one can remove trees of total top measure at most
\(C a^{-2}\norm f_2^2\) leaving \(B(\cP)\le a\).
\end{lemma}
\begin{proof}
For fixed \(\eta\) and a set \(\cA\) of incomparable bitiles with
\(j(P)\ge h=h_\eta\), we first show
\begin{equation}\label{eq:shiftgram}
 \biggl\|\sum_{P\in\cA}\eps_P\sqrt{|I_P|}\,
       \phi_{\tau_\eta I_P,\omega_P}\biggr\|_2^2
 \le C(1+h)\sum_{P\in\cA}|I_P|,\qquad |\eps_P|\le1 .
\end{equation}
The diagonal gives the sum of the masses and distinct packets at the
same depth are orthogonal. Fix \(P\) at depth \(j\) and consider all
\(Q\) at depths \(k>j\) with \(\omega_Q\supsetneq\omega_P\).
The \(I_Q\)'s are disjoint, since their frequency parents all meet
\(\omega_P\) and the original bitiles are incomparable.
For \(k<j+h\) the trivial bound from \eqref{eq:gram} after multiplication
by the two square roots of masses is \(|I_Q|\). At each such depth
one can sum more precisely by grouping \(\tau_\eta I_Q\) by their
generation \(j\) ancestor \(J\). Their total mass per \(J\) is at most
\(|J|=|I_P|\), and the bound in \eqref{eq:gram} supplies the summable
weights between \(\tau_\eta I_P\) and \(J\). This costs \(C|I_P|\)
per depth. For \(k\ge j+h\) the generation \(j\) ancestor of \(I_Q\)
is unchanged by \(\tau_\eta\). The original disjointness now gives the
same bound \(C|I_P|\) for all these depths together. This proves
\eqref{eq:shiftgram} upon summing over \(P\).

Take the maximal violators of \eqref{eq:point} for this displacement.
Choose the phases in \eqref{eq:shiftgram} to pair positively with \(f\).
If \(L\) denotes their total mass, Cauchy--Schwarz gives
\[
 a w_\eta^{-1/3}L\le C(1+h)^{1/2}\norm f_2 L^{1/2}.
\]
Thus \(L\lesssim (1+h)w_\eta^{2/3}a^{-2}\norm f_2^2\).
Repeat on the residual set for every displacement used in this
finite model. Sum by \eqref{eq:pressure}.
\end{proof}

\begin{lemma}[Energy selection]\label{lem:energy}
Suppose \(|c_P|\le C_0a\) for all \(P\) in the collection, with
\(a>0\). One can remove trees of total top measure at most
\(C(1+C_0^2)a^{-2}\norm f_2^2\) leaving size at most \(a\).
\end{lemma}
\begin{proof}
Select a pair \(Q,\xi\) for which the expression in
\eqref{eq:size} exceeds \(a^2\). Choose the least possible \(\xi\)
for the left input model and the greatest for the right input model.
Remove its full tree and record the lacunary part. Continue until no
violation remains. Let \(\cA\) be the union of the recorded parts,
\(U(P)\) the spatial top of the tree recording \(P\), and
\(L\) the sum of top measures. Set
\[
 E=\sum_{P\in\cA}|I_P||c_P|^2\ge a^2 L .
\]
We check the separation used for the off-diagonal terms. If \(P,R\)
are recorded and \(\omega_P\subsetneq\omega_R\), then
\(\Omega_P\subseteq\omega_R\). They cannot be in the same recorded
part. In the left input model the top frequency for \(P\) belongs
to \(\omega_R\), strictly below the top frequency for \(R\).
The tree recording \(P\) must have been selected first. Indeed, a pair
violating the size bound at a later step was already eligible at every
earlier step, since its top was present and its sum in \eqref{eq:size}
could only decrease. Thus the chosen top frequencies are nondecreasing.
In the right input model both the frequency inequality and the
monotonicity reverse, giving the same order of selection. Consequently
\begin{equation}\label{eq:strong-disj}
 I_R\cap U(P)=\varnothing .
\end{equation}
Otherwise \(I_R\subset U(P)\) and the frequency parent of \(R\)
would include the frequency interval of the earlier top, so \(R\)
would already have been removed.

For fixed \(P\) the \(I_R\) in \eqref{eq:strong-disj} are pairwise
disjoint. For different lengths this follows by applying the same
separation to the pair, and at equal lengths from distinctness.
Put \(j=j(P)\), \(U(P)\in\cD_d\).
All their generation \(j\) ancestors are outside \(U(P)\).
By \eqref{eq:gram}, grouping by these ancestors as in
\eqref{eq:shiftgram}, we obtain
\[
 \sum_{\omega_R\supsetneq\omega_P}
 \sqrt{|I_P||I_R|}\,|\ip{\phi_P}{\phi_R}|
 \le |I_P|\sum_{h_\eta>j-d} w_\eta
 \lesssim |I_P|\rho^{j-d}.
\]
At each depth the cylinders in a single tree are disjoint. Thus
\(\sum_{P\in\cA}|I_P|\rho^{j(P)-d(P)}\lesssim L\), with
\(d(P)\) the depth of \(U(P)\). Equal-depth packets are orthonormal.
Expanding the square now gives
\[
 \biggl\|\sum_{P\in\cA}\ip f{\phi_P}\phi_P\biggr\|_2^2
 \le E+C C_0^2a^2 L\le (1+C C_0^2)E .
\]
Pair with \(f\) to conclude \(E\lesssim(1+C_0^2)\norm f_2^2\).
\end{proof}

\section{The tree estimate}\label{sec:tree}

Suppose the current upper set has density at most \(b\), and
\begin{equation}\label{eq:Gbound}
 |I_P\cap G|\le\beta |I_P|\qquad(P\in\cP),\qquad 0<\beta\le1 .
\end{equation}
We use either of the following two hypotheses at height \(a\).
\begin{itemize}
\item[(i)] Each \(I_P\) meets \(\{\cM|f|\le a\}\).
\item[(ii)] \(\size(\cP)\le a\) and \(B(\cP)\le a\).
\end{itemize}
Under (i) the size is at most \(Ca\) by Lemma~\ref{lem:initial}.
Under either hypothesis, for \(j=j(P)\) we have
\begin{equation}\label{eq:localcontrol}
 \sum_{\eta}(1+h_\eta)w_\eta
        |c(\tau_\eta I_P,\omega_P)|\lesssim a .
\end{equation}
Use \eqref{eq:double} in (i), and \eqref{eq:pressure} in (ii).

\begin{proposition}[Tree estimate]\label{prop:tree}
Let \(\cT=\{P\in\cP:P\le Q\}\), where \(Q\in\cP\).
Under the assumptions above,
\begin{equation}\label{eq:tree}
 |\cL(\cT)|\le C_r a b\,\beta^{1/r}|I_Q|.
\end{equation}
\end{proposition}

\begin{proof}
Write \(U=I_Q\in\cD_d\), and fix any \(\xi\in\Omega_Q\).
For \(d\le j\le D\) write \(\Omega_j\) for the dyadic interval of
length \(2^{j+1}\) through \(\xi\), and \(\omega_j,\omega_j^*\) for
its input and testing children. Let
\[
 E_j=\bigcup_{\substack{P\in\cT\\ j(P)=j}}I_P,\qquad
 g_j=e_{-\lambda_\xi}P_{\omega_j}f .
\]
Here \(E_j\) denotes a spatial set, with the conditional expectations
of Section~\ref{sec:levels} no longer in use in this proof.
The sets \(E_j\) decrease, because every intermediate bitile below
\(Q\) and above a member of the tree belongs to the current upper set.
For each cylinder \(I\) of generation \(j\) in \(E_j\), and
\(x,x'\in I\) in the same generation \(k\ge j\) cylinder,
\begin{equation}\label{eq:slow}
 |g_j(x)|\lesssim a,\qquad |g_j(x)-g_j(x')|\lesssim a4^{j-k}.
\end{equation}
Indeed, writing \(\omega_j=[t,t+2^j)\) we have
\(|\lambda_t-\lambda_\xi|\le (4^{j+1}-1)/3\) since the indices
agree above place \(j\). Use \eqref{eq:expand}, \eqref{eq:amp},
\eqref{eq:osc} and \eqref{eq:localcontrol}. Demodulation is the same
at every depth of the tree.

\subsection*{The lacunary depths}
Put \(\mathcal J=\{j:\xi\in\omega_j^*,\ d\le j\le D\}\).
For \(x\in U\) let \(R(x)\) be the variation, starting with zero, of
the consecutive partial sums of
\[
     \bigl(\1_{E_j}(x)g_j(x):j\in\mathcal J\bigr)
\]
in increasing depth order. We show
\begin{equation}\label{eq:R}
                 \int_U R\dd\mu\lesssim_r a|U| .
\end{equation}
At each lacunary depth retain the packets centered in \(E_j\), writing
\[
 p_j=e_{-\lambda_\xi}
       \sum_{\substack{P\in\cT\\j(P)=j}}\ip f{\phi_P}\phi_P,
 \qquad p=\sum_{j\in\mathcal J}p_j.
\]
Use \(p_j=0\) at other depths. The lacunary frequency children are
disjoint. Orthogonality and the size estimate give
\(\norm p_2^2\lesssim a^2|U|\).
By the signed digit identity in Lemma~\ref{lem:local}, \(p_j\)
belongs to the range of \(S_{j+1}^\sigma-S_j^\sigma\) with the
same signs at every depth. In particular, \(S_d^\sigma p=0\) and
\(S_{m+1}^\sigma p=\sum_{j=d}^m p_j\) for \(d\le m\le D\).
Hence the variation of these partial sums has weak \(L^2\) norm
at most \(C_r a|U|^{1/2}\) by \eqref{eq:signedvar}. Its integral
over \(U\) is at most \(C_r a|U|\) by integrating the weak bound.
At each \(x\), retention of just the initial segment with \(x\in E_j\)
can only decrease this variation.

It remains to show
\begin{equation}\label{eq:boundary}
 \sum_{j\in\mathcal J}\int_{E_j}|g_j-p_j|\dd\mu\lesssim a |U|.
\end{equation}
This suffices since the variation of partial sums is bounded by the
sum of the moduli of the increments. We give details of both versions
of the boundary estimate.

\subsection*{Counting displaced boundary cylinders}
For a displacement \(\eta\) denote by \(\cB_{j,\eta}\) the generation
\(j\) cylinders \(I\subset E_j\) for which \(\tau_\eta I\) is outside
\(E_j\). Omit nonexistent displacements. Then
\begin{equation}\label{eq:count}
 \sum_{j=d}^D\sum_{I\in\cB_{j,\eta}} |I|\le 2h_\eta |U|.
\end{equation}
For \(j-d<h_\eta\) this follows by counting depths. At later depths
all the images lie in \(E_{j-h_\eta}\setminus E_j\), since a change
of the last \(h_\eta\) digits preserves the earlier prefix. At each
depth the images are disjoint, and a point belongs to at most
\(h_\eta\) of these differences of nested sets. This also proves
the pointwise multiplicity bound for the images at later depths.

By \eqref{eq:expand} and \eqref{eq:amp} the left side of
\eqref{eq:boundary} is bounded by
\begin{equation}\label{eq:badtotal}
 \sum_{\eta}w_\eta\sum_{j\in\mathcal J}
      \sum_{I\in\cB_{j,\eta}} |I|\,|c(\tau_\eta I,\omega_j)|.
\end{equation}
Under (ii) use \( |c(\tau_\eta I,\omega_j)|\le a w_\eta^{-1/3}\).
Now \eqref{eq:count} and \eqref{eq:pressure} give
\eqref{eq:boundary}.

Under (i), insert the first bound of \eqref{eq:coefM} into
\eqref{eq:badtotal}. Fix \(\eta,\zeta\), put
\(\gamma=\eta\oplus\zeta\), \(H=h_\eta+h_\zeta\).
Apart from the factor \(w_\eta w_\zeta\), the quantity to sum is
\begin{equation}\label{eq:twoshift}
 \sum_{j\in\mathcal J}\sum_{I\in\cB_{j,\eta}}
                  \int_{\tau_\gamma I}|f|\dd\mu ,
\end{equation}
with both shifts defined at depth \(j\). There are three cases.
\begin{enumerate}
\item If \(\tau_\gamma I\subset E_j\), its average of \(|f|\) is at
most \(a\), by the good point on that cylinder. These terms cost
at most \(2ah_\eta |U|\) by \eqref{eq:count}.
\item If \(\tau_\gamma I\) is outside \(E_j\) and \(j-d\ge h_\gamma\),
the images have multiplicity at most \(h_\gamma\) in \(U\), by
the proof of \eqref{eq:count} applied to \(\gamma\). The cost is at most
\(h_\gamma\int_U|f|\dd\mu\le h_\gamma a|U|\).
\item At the remaining depths \(j=d+l\) with \(l<h_\gamma\), the
images for a fixed \(j\) are disjoint subsets of
\(\tau_{\lfloor\gamma/2^l\rfloor}U\). At a good point \(x_0\in U\)
the resulting bound, summed with the weights \(w_\eta w_\zeta\)
over all pairs and depths, is at most \(|U|\cM|f|(x_0)\), by
\eqref{eq:majorant} and \(h_\gamma\le H\).
\end{enumerate}
Summation proves \eqref{eq:boundary} under (i) as well. This establishes
\eqref{eq:R}.

\subsection*{Inserting the moving cuts}
Partition \(U\) into maximal cylinders \(J\) which contain no
\(I_P\) of the tree as a subset, equality included in the exclusion.
They exist since the model is finite. Each \(J\) has depth \(k>d\).
Its parent contains a tree cylinder, so the bitile with that parent
and frequency \(\Omega_{k-1}\) belongs to the tree. On \(J\) the
active depths are precisely \(d,\ldots,k-1\).
By \eqref{eq:slow} and subadditivity of variation,
\[
 \sup_{x,x'\in J}|R(x)-R(x')|
 \lesssim a\sum_{j=d}^{k-1}4^{j-k}\lesssim a .
\]

Fix \(x\in J\). At lacunary depths the testing children are nested,
increasing with \(j\). Write \(\Omega_j=[u_j,v_j)\).
In the left input model the condition
\(N_i(x)\in\omega_j^*\) for a fixed cut is a final segment of these
depths, and \(N_{i-1}(x)\le u_j\) is an initial segment.
In the right input model the corresponding conditions are
\(N_{i-1}(x)-1\in\omega_j^*\) and \(N_i(x)\ge v_j\).
Thus each cut selects a consecutive string of active lacunary depths.
These strings are pairwise disjoint since one parent selects at most
one cut. Their sums have \(\ell^r\) norm bounded by \(R(x)\), by
including their endpoints in one partition of the partial sums.

At the other depths all testing children are disjoint, since the
input child contains \(\xi\). A selected increment interval \([a',b')\)
must include \(\xi\) in the input child, so there is at most one such
increment interval. Its testing index belongs to at most one of the
disjoint testing children. Hence this entire part costs at most \(Ca\)
before multiplication by the coefficients. All active testing indices
are in \(\Omega_{k-1}\), where \(k\) again denotes the depth of \(J\).
H\"older's inequality in the cut index bounds the integrand in
absolute value on \(J\cap G\) by
\[
 (R(x)+Ca)
 \biggl(\sum_{\nu_i(x)\in\Omega_{k-1}}|\alpha_i(x)|^s\biggr)^{1/s}.
\]
Apply H\"older's inequality in space, using \eqref{eq:density}
and \eqref{eq:Gbound} on the parent of \(J\). The integral over
\(J\cap G\) is at most
\[
 Cb\beta^{1/r}|J|\,(\inf_J R+Ca).
\]
Sum in \(J\) and use \eqref{eq:R}. This proves \eqref{eq:tree}.
\end{proof}

\section{Summing the trees}\label{sec:sum}

We first formalize the combination of the three selections. It is
important that the displaced point test is imposed only after its
first packing cost is affordable.

\begin{lemma}[Summation]\label{lem:sum}
Let \(\cP\) be an upper set in \(U_0\) satisfying \eqref{eq:Gbound}.
Suppose every \(I_P\) meets \(\{\cM|f|\le a_0\}\), where \(a_0>0\).
Let \(A\ge\norm f_2^2\), \(B\ge |U_0\cap G|\) be positive. Then
\begin{equation}\label{eq:series}
 |\cL(\cP)|\lesssim_r \beta^{1/r}
 \sum_{\lambda\in 2^{\mathbb Z}}\lambda
 \min\biggl(a_0,\sqrt{\frac A\lambda}\biggr)
 \min\biggl(\beta^{1/s},\biggl(\frac B\lambda\biggr)^{1/s}\biggr).
\end{equation}
\end{lemma}
\begin{proof}
Let \(\lambda\) run through increasing dyadic numbers, starting so
small that both minima equal their initial constants. At step
\(\lambda\) first reduce density to the second minimum by
Lemma~\ref{lem:dens} if it decreases. This costs top measure at most
\(\lambda\). If the first minimum is strictly less than \(a_0\), put
\(a=\sqrt{A/\lambda}\), apply Lemma~\ref{lem:point} at \(a\), then
Lemma~\ref{lem:energy} at \(a\). The latter is applicable since the
point test at displacement zero controls \(|c_P|\). The two selections
cost total top measure \(O(\lambda)\). This leaves both bounds of (ii)
at height \(a\).

For every removed tree use the estimates valid just before the step.
They have either form (i) at height \(a_0\), or form (ii) at the
preceding height. Both previous minima differ by at most a factor
two from the current ones. All bounds persist under further removal.
Proposition~\ref{prop:tree} thus gives the summand in
\eqref{eq:series} up to a constant. In the finite model any residual
bitile after arbitrarily many steps has density zero and contributes
zero. This proves the lemma.
\end{proof}

\subsection{Small input support}
Let \(|f|\le\1_F\), \(A=|F|\), and let \(G_0\) be an arbitrary
measurable set of measure \(B>0\). Assume \(0<A\le B\).
By the weak \((1,1)\) bound for \(\cM\), the set
\[
 G=G_0\cap\{\cM|f|\le C A/B\}
\]
has measure at least \(B/2\) for an absolute \(C\).
Restrict the model to cylinders meeting \(G\). This is an upper set,
and the other terms integrate to zero. Apply Lemma~\ref{lem:sum} with
\(\beta=1\) and \(a_0=C A/B\). Constants inside the minima may be
pulled outside. Splitting at \(B\) and \(B^2/A\) gives the bound
\begin{align*}
 |\cL(\cP)|\lesssim_r{}&
 \frac AB\sum_{\lambda\le B}\lambda
 +\frac AB B^{1/s}\sum_{B<\lambda\le B^2/A}\lambda^{1-1/s}\\
 &+A^{1/2}B^{1/s}\sum_{\lambda>B^2/A}\lambda^{1/2-1/s}
 \lesssim_r A^{1/s}B^{1/r}.
\end{align*}
The sums are dyadic and \(1<s<2\).

\subsection{Large input support}
Suppose \(A>B\). We use \(G=G_0\).
For a spatial cylinder set
\[
 m(I)=\sup_{J\supseteq I}\frac{|J\cap G|}{|J|},
\]
where \(J\) ranges over cylinders. This quantity is nondecreasing
under passage to a descendant. Start with the upper set
\(m(I_P)\le\beta_0=B/A\). The \(L^\infty\) bound for \(\cM\)
allows \(a_0=C\). Using \eqref{eq:series} with \(\beta=\beta_0\)
and splitting at \(\lambda=A\) gives
\[
 |\cL|\lesssim_r
 \beta_0\sum_{\lambda\le A}\lambda
 +\beta_0^{1/r}A^{1/2}B^{1/s}
   \sum_{\lambda>A}\lambda^{1/2-1/s}
 \lesssim_r B .
\]

For each successive band \(\gamma<m(I_P)\le\beta\) with
\(\beta=\min(2\gamma,1)\), starting at \(\gamma=\beta_0\), let
\(U\) range over the maximal cylinders with average of \(\1_G\)
greater than \(\gamma\). They are disjoint, and their total mass
is at most \(B/\gamma\). Inside each \(U\) the band is exactly the
upper set \(m(I_P)\le\beta\) in the universe \(I_P\subseteq U\).
Discard empty collections. In the remaining ones
\(|G\cap U|\le\beta |U|\).

For \(f\1_U\) use \eqref{eq:series} with \(A\) there replaced by
\(|U|\), \(B\) by \(\beta |U|\), and \(a_0=C\). Splitting at
\(\lambda=|U|\) as above costs at most \(C_r\beta |U|\).
For \(f\1_{K\setminus U}\), write \(U\in\cD_d\) and fix \(x\in U\).
At a fixed depth \(j\ge d\), a given cut can select at most one
parent, since its testing index specifies that parent. Conversely
each parent selects at most one cut. Thus Cauchy--Schwarz,
\(\norm{\alpha(x)}_{\ell^2}\le\norm{\alpha(x)}_{\ell^s}\le1\),
and \eqref{eq:exterior} bound the absolute contribution at depth \(j\)
by \(C\rho^{j-d}\). Summing in \(j\) and integrating over \(G\cap U\)
costs at most \(C\beta|U|\). This localization keeps the original
linearization fixed throughout. Summing over \(U\) costs \(C_r B\)
per band. Consequently the whole form satisfies
\begin{equation}\label{eq:large}
             |\cL|\lesssim_r B\bigl(1+\log(A/B)\bigr).
\end{equation}

\subsection{Interpolation and convergence}
Use the norming linearization for the truncated variation and add the
two models. We have found \(G\subseteq G_0\), \(|G|\ge B/2\), such that
\begin{equation}\label{eq:major}
 \int_G V^r(T_N f:0\le N\le 2^D)\dd\mu
 \lesssim_r
 \begin{cases}
    A^{1/s}B^{1/r},&A\le B,\\
    B(1+\log(A/B)),&A>B .
 \end{cases}
\end{equation}
For each \(s\le t<\infty\) this is at most \(C_{t,r}A^{1/t}B^{1-1/t}\).
Taking \(G_0\) to be a superlevel set gives restricted weak type
\((t,t)\), uniformly in \(D\). This proves \eqref{eq:restricted}
by monotone convergence.

Here are details of the strong interpolation step. For \(s<p<\infty\)
choose \(s\le t_0<p<t_1<\infty\). Write \(V_D\) for the truncated
operator. For \(i=0,1\), the restricted bounds imply
\[
 \norm{V_D f}_{t_i,\infty}\lesssim_{t_i,r}
 \sum_{n\in\mathbb Z}2^n|\{2^n\le |f|<2^{n+1}\}|^{1/t_i}.
\]
Indeed \(V_D\) is sublinear. Integration of the distribution function
shows that the weak norm at \(t_i>1\) is equivalent to
\(\sup_{|E|>0}|E|^{-1+1/t_i}\int_E |\,\cdot\,|\dd\mu\).
For a simple function define
\[
 u_n=2^n|\{2^n\le |f|<2^{n+1}\}|^{1/p},\qquad
 L_0(k)=\{n:n\ge k\},\qquad L_1(k)=\{n:n<k\}.
\]
At height \(2^k\) apply the \(t_i\) bound to levels in \(L_i(k)\).
The union bound at half the height gives
\[
 2^{kp}\mu\{V_Df>2^k\}
 \lesssim_{p,r}
 \sum_{i=0}^1
 \biggl(\sum_{n\in L_i(k)}
      2^{(n-k)(1-p/t_i)}u_n^{p/t_i}\biggr)^{t_i}.
\]
The two one-sided geometric kernels are summable. Young's inequality
on the integers and summation in \(k\) give the strong bound with
right side \(C_{p,r}\sum_n u_n^p\). For fixed \(D\) the operator is
continuous on \(L^p\), being built from finitely many bounded
projections. Density and then monotone convergence prove sufficiency
in Theorem~\ref{thm:main}.

\begin{proof}[Proof of Corollary~\ref{cor:carleson}]
Choose finite \(r>\max(2,p')\). The maximal estimate follows from
\(T_0=0\). The kernels \(D_j\) have uniformly bounded absolute row
and column integrals by \eqref{eq:amp}, and their absolute mass
outside \(I_k(x)\) is \(O(\rho^{j-k})\) for \(j\ge k\).
Their integral is one. Splitting the reconstruction error at
\(I_k(x)\) gives uniform convergence of the level sums for continuous
functions, first sending \(j\) and then \(k\) to infinity.
Thus exponential polynomials are dense in \(L^p\).
Uniform boundedness and eventual exact reconstruction on polynomials
give \(L^p\) convergence of all sums. Finite variation forces the scalar
sequence to be Cauchy almost everywhere. Its limit agrees with \(f\)
by the norm convergence.
\end{proof}

\section{Sharpness}\label{sec:sharp}

We separate the obstruction from fine cuts within a level from that
already present along entire levels.

\begin{proposition}[Cylinder test]\label{prop:test}
Let \(1<p<\infty\), \(j\ge1\) and \(f_j=\1_{I_j(0)}\). Then
\[
 \bigl\|V^{p'}(T_N f_j:0\le N\le 2^j)\bigr\|_p
 \ge \cos(4\pi/9)\biggl(\frac j2\biggr)^{1/p}\norm{f_j}_p .
\]
\end{proposition}
\begin{proof}
Fix \(0\le l<j\) and \(x\in I_l(0)\setminus I_{l+1}(0)\).
Take the partition into \(2^{j-l}\) blocks of length \(2^l\).
For \(t\) the start of one of these blocks,
\[
 e_{-\lambda_t}(x)(T_{t+2^l}-T_t)f_j(x)
 =\sum_{n=0}^{2^l-1}\int_{I_j(0)}
       e_{\lambda_n}(x)e_{-\lambda_{t+n}}(y)\dd\mu(y).
\]
Here \(\lambda_{t+n}=\lambda_t+\lambda_n\). Both
\(\lambda_n x\) and \(\lambda_{t+n}y\) belong to \([0,2/9]\), by
\(x\le(2/3)4^{-l}\), \(y\le(2/3)4^{-j}\), and
\(\lambda_{2^m-1}=(4^m-1)/3\). Thus every integrand has real part at
least \(c=\cos(4\pi/9)>0\). Each increment has modulus at least
\(c2^{l-j}\). On this ring the variation is therefore at least
\(c2^{(j-l)/p'}2^{l-j}=c2^{(l-j)/p}\). The rings are disjoint and
have masses \(2^{-l-1}\), so integration gives the lower bound
\(c^p j2^{-j-1}\) for the \(p\)-th power of the norm. Since
\(\norm{f_j}_p^p=2^{-j}\), this proves the proposition.
\end{proof}

By monotonicity of variation this rules out every \(r\le p'\).
In particular, at \(p=2\) it gives growth at least of order
\(\sqrt j\) for truncations through \(2^j\) terms.

\begin{proposition}[The exponent two]\label{prop:two}
For every \(2<p<\infty\), the map \(f\mapsto V^2(T_{2^j}f:j\ge0)\)
is unbounded on \(L^p(\mu)\).
\end{proposition}
\begin{proof}
We recall the random walk argument of \cite[Section 7]{CM} in the
weaker form needed here. See Qian \cite{Qian} for more precise results on
variation of partial sum processes. Let \(Z_k\) be the partial sums of
independent standard real Gaussians, \(Z_0=0\). Define
\[
  X_m=2^{-m}V^2(Z_k:0\le k\le 2^m)^2,\qquad A_m=\E X_m.
\]
These expectations are finite. Concatenation of partitions on
successive blocks gives, for fixed \(l\le m\),
\[
 X_m\ge 2^{l-m}\sum_{i=1}^{2^{m-l}} X_l^{(i)},
\]
where the terms are independent copies. Hence \(A_m\) is nondecreasing.
If its limit \(A\) were finite, the weak law for a fixed sufficiently
large \(l\) would give \(\Prb(X_m<A-\eps)\to0\) for every \(\eps>0\).
It follows that \(\E(A-X_m)_+\to0\), and then
\(\E|X_m-A|\to0\) by convergence of the expectations.
But \(X_m\ge2^{-m}|Z_{2^m}|^2\), whose distribution is fixed and
unbounded. This contradiction proves \(A_m\to\infty\).

Take the independent signs \(\eps_i=2\omega_i-1\) on \(K\), and put
\(g_n=n^{-1/2}\sum_{i=1}^n\eps_i\). Khintchine's inequality gives
\(\sup_n\norm{g_n}_p<\infty\) for each finite \(p\).
For \(n=2^m L\) the vector \((E_{kL}g_n)_{k=0}^{2^m}\) converges in
law as \(L\to\infty\) to \((2^{-m/2}Z_k)_{k=0}^{2^m}\), by the central
limit theorem on independent blocks. Squared variation of a finite
vector is nonnegative and continuous. Truncating it from above and
then removing the truncation yields
\[
 \liminf_{L\to\infty}\norm{V^2(E_jg_{2^m L}:0\le j\le 2^m L)}_2^2
 \ge A_m .
\]
By \eqref{eq:compare} the difference sequence
\((T_{2^j}g_n-E_jg_n)_j\) has \(2\)-variation bounded in \(L^2\)
uniformly in \(n\). The triangle inequality and \(A_m\to\infty\)
force unbounded \(L^2\) norms for the Fourier level variations.
Their \(L^p\) norms dominate the \(L^2\) norms for \(p>2\), as claimed.
\end{proof}

Together the two propositions and monotonicity in \(r\) prove the
necessity in Theorem~\ref{thm:main}. The cylinder argument uses
partitions chosen according to the point \(x\), while the second
obstruction persists along the prescribed level sequence.

\clearpage
\section*{Preparation of the manuscript}
The question grew out of the study of level sums and fixed intervals in
\cite{CM,CLP}. OpenAI's ChatGPT (Codex) was used to search the literature,
develop the proofs and draft the manuscript in \LaTeX. Its contributions
included the displacement estimate, the selection and tree arguments,
and the sharpness examples. The text was primarily AI-generated.

Python was used to check the decomposition in \eqref{eq:rules} for
all nonempty integer intervals in \([0,512)\) and to test the selection
of lacunary depths for finite strings of cuts. NumPy was used to
test packet bounds on finite samples. SymPy was used to verify
the rational polynomial calculations in Lemma~\ref{lem:w}.
The manuscript was compiled using pdf\LaTeX. The arguments above
are analytic and independent of these checks. No formal proof
assistant was used.

\end{document}